\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs}
\usepackage{tikz}
\definecolor{linkblue}{RGB}{0,90,220}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,filecolor=linkblue]{hyperref}
\usepackage{xurl}

\newcommand{\repo}{https://github.com/alonamit1729/planar-distance-sets}
\newcommand{\reporef}{fourteen-points-v1}
\newcommand{\gfile}[2]{\href{\repo/blob/\reporef/#1}{\texttt{#2}}}
\newcommand{\gdir}[2]{\href{\repo/tree/\reporef/#1}{\texttt{#2}}}
\newcommand{\gurl}[1]{\begingroup\edef\x{\repo/#1}\expandafter\url\expandafter{\x}\endgroup}
\newcommand{\cell}[2]{\href{https://affinemess.com/fixed-distances.html\##1}{#2}}
\newcommand{\tabl}[2]{\href{https://affinemess.com/fixed-distances.html#1}{\mbox{#2}}}

\newtheorem*{main}{Main Theorem}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Rc}[1]{R_{#1}^{+}}
\newcommand{\run}[1]{\smallskip\noindent\emph{#1}}

\newcommand{\tri}[7]{\begin{scope}[shift={(#1,#2)}]
  \foreach \a/\b/\c/\d in {#6} {\draw[line width=.5pt,black!50] ({.5*(\a+.5*\b-#3)},{.5*(.8660254*\b-#4)}) -- ({.5*(\c+.5*\d-#3)},{.5*(.8660254*\d-#4)});}
  \foreach \a/\b in {#5} {\fill ({.5*(\a+.5*\b-#3)},{.5*(.8660254*\b-#4)}) circle (1.7pt);}
  \node at (0,-1.45) {\footnotesize #7};\end{scope}}
\newcommand{\squ}[7]{\begin{scope}[shift={(#1,#2)}]
  \foreach \a/\b/\c/\d in {#6} {\draw[line width=.5pt,black!50] ({.5*(\a-#3)},{.5*(\b-#4)}) -- ({.5*(\c-#3)},{.5*(\d-#4)});}
  \foreach \a/\b in {#5} {\fill ({.5*(\a-#3)},{.5*(\b-#4)}) circle (1.7pt);}
  \node at (0,-1.45) {\footnotesize #7};\end{scope}}
\newcommand{\gon}[5]{\begin{scope}[shift={(#1,#2)}]
  \foreach \j in {1,...,#3} {\draw[line width=.5pt,black!50] ({90+360*\j/#3}:1) -- ({90+360*(\j+1)/#3}:1);}
  \foreach \j in {1,...,#3} {\fill ({90+360*\j/#3}:1) circle (1.7pt);}
  \ifnum#4=1 \fill (0,0) circle (1.7pt);\fi
  \node at (0,-1.45) {\footnotesize #5};\end{scope}}

\title[Planar eight-distance sets with at least fourteen points]{Planar eight-distance sets\\ with at least fourteen points}
\author{Alon Amit}
\author{Claude (Anthropic)}
\date{4 January 2027}

\begin{document}

\begin{abstract}
We determine all sets of at least $14$ points in the plane with at most $8$ distinct distances. Each of them is similar to a subset of one of $20$ sets: $14$ pieces of the triangular lattice, one piece of the square lattice, the
vertices of the regular $16$-gon and of the regular $17$-gon, and the vertices of the regular $13$-gon, $14$-gon and $15$-gon together with the centre. Up to similarity there are exactly $1{,}990$ such sets with $14$ points, and
$588$, $139$, $27$, $5$ and $1$ with $15$, $16$, $17$, $18$ and $19$ points. We also show that a planar set that contains one of them and has at most $9$, $10$, $11$, $12$ or $13$ distances has at most $21$, $24$, $27$, $27$ or $31$ points,
and that these bounds are attained. The proof is computer-assisted. Every equality that it uses is proved in exact arithmetic, and the results of the search programs, of the SAT solver and of the computer algebra system have certificates that are checked separately.
The first author has checked the logic of the argument. The paper has not been peer-reviewed yet.
\end{abstract}

\maketitle

\section{Introduction}

For a finite set $X\subset\R^2$ let $\Delta(X)$ be the number of different distances between two points of $X$, and let $g(k)=\max\{|X| : \Delta(X)\le k\}$. Erdős and Fishburn \cite{EF} determined $g(k)$ for $k\le5$, and they conjectured
that for $k\ge7$ every set of $g(k)$ points with at most $k$ distances is similar to a subset of the triangular lattice. It is known that $g(5)=12$ \cite{EF,Sh}, $g(6)=13$ \cite{W,SO}, $g(7)=16$ \cite{G7} and $g(8)=19$ \cite{G8}, and that the
conjecture is true for $k=7$ and $k=8$.

This paper is about sets with at most $8$ distances whose size is close to the maximum. The exhaustive enumeration of those sets has been essential in determining $g(k)$ for $9\le k\le11$ \cite{B}, which is the main motivation behind this paper. We determine all sets with at most $8$ distances that
have at least $14$ points. There are many, but they all come from a short list. A \emph{piece} of a lattice is a
finite subset of it. We write $R_n$ for the vertex set of a regular $n$-gon, and $\Rc{n}$ for $R_n$ together with its centre. A similarity may reverse the orientation, so mirror images are similar.

\begin{main}
Let $X$ be a finite set in the plane with $|X|\ge14$ and $\Delta(X)\le8$. Then $X$ is similar to a subset of one of the $20$ sets in Figure~\ref{fig:max}. These are $14$ pieces of the triangular lattice, one piece of the square lattice, and the sets
$\Rc{13}$, $\Rc{14}$, $\Rc{15}$, $R_{16}$ and $R_{17}$.
\end{main}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\tri{0.00}{0.00}{1.000}{1.732}{-2/2,-2/3,-2/4,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,0/4,1/0,1/1,1/2,1/3,2/0,2/1,2/2}{-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-1/3,-2/4/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,-1/4/0/4,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/0/4,0/3/1/2,0/3/1/3,0/4/1/3,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/1/3,1/2/2/1,1/2/2/2,1/3/2/2,2/0/2/1,2/1/2/2}{$19$ points ($16$)}
\tri{3.10}{0.00}{1.500}{1.732}{-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,0/4,1/0,1/1,1/2,1/3,2/0,2/1,2/2,3/0,3/1}{-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,-1/4/0/4,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/0/4,0/3/1/2,0/3/1/3,0/4/1/3,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/1/3,1/2/2/1,1/2/2/2,1/3/2/2,2/0/2/1,2/0/3/0,2/1/2/2,2/1/3/0,2/1/3/1,2/2/3/1,3/0/3/1}{$18$ points ($16$)}
\gon{6.20}{0.00}{17}{0}{$17$ points}
\gon{9.30}{0.00}{16}{0}{$16$ points}
\gon{12.40}{0.00}{15}{1}{$16$ points}
\tri{0.00}{-3.20}{1.000}{1.299}{-2/2,-2/3,-1/1,-1/2,-1/3,0/0,0/1,0/2,0/3,1/0,1/1,1/2,1/3,2/0,2/1,3/0}{-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-1/2,-2/3/-1/3,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/0/2,-1/3/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,0/3/1/3,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/1/3,1/2/2/1,2/0/2/1,2/0/3/0,2/1/3/0}{$16$ points ($19$)}
\tri{3.10}{-3.20}{1.250}{1.299}{-2/3,-1/1,-1/2,-1/3,0/0,0/1,0/2,0/3,1/0,1/1,1/2,1/3,2/0,2/1,2/2,3/0}{-2/3/-1/2,-2/3/-1/3,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/0/2,-1/3/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,0/3/1/3,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/1/3,1/2/2/1,1/2/2/2,1/3/2/2,2/0/2/1,2/0/3/0,2/1/2/2,2/1/3/0}{$16$ points ($19$)}
\tri{6.20}{-3.20}{0.000}{1.732}{-3/2,-3/3,-2/1,-2/2,-2/3,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,1/0,1/1,2/0}{-3/2/-3/3,-3/2/-2/1,-3/2/-2/2,-3/3/-2/2,-3/3/-2/3,-2/1/-2/2,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-1/2,-2/3/-1/3,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,1/0/1/1,1/0/2/0,1/1/2/0}{$16$ points ($19$)}
\tri{9.30}{-3.20}{0.250}{1.732}{-3/3,-2/1,-2/2,-2/3,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,1/0,1/1,1/2,2/0}{-3/3/-2/2,-3/3/-2/3,-2/1/-2/2,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-1/2,-2/3/-1/3,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0}{$16$ points ($19$)}
\tri{12.40}{-3.20}{-1.000}{1.732}{-4/2,-4/3,-3/1,-3/2,-3/3,-2/1,-2/2,-2/3,-2/4,-1/1,-1/2,-1/3,-1/4,0/0,0/1,1/0}{-4/2/-4/3,-4/2/-3/1,-4/2/-3/2,-4/3/-3/2,-4/3/-3/3,-3/1/-3/2,-3/1/-2/1,-3/2/-3/3,-3/2/-2/1,-3/2/-2/2,-3/3/-2/2,-3/3/-2/3,-2/1/-2/2,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-1/3,-2/4/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/3/-1/4,0/0/0/1,0/0/1/0,0/1/1/0}{$16$ points ($19$)}
\tri{0.00}{-6.40}{-0.750}{1.732}{-4/3,-3/1,-3/2,-3/3,-2/1,-2/2,-2/3,-2/4,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,1/0}{-4/3/-3/2,-4/3/-3/3,-3/1/-3/2,-3/1/-2/1,-3/2/-3/3,-3/2/-2/1,-3/2/-2/2,-3/3/-2/2,-3/3/-2/3,-2/1/-2/2,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-1/3,-2/4/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0}{$16$ points ($19$)}
\tri{3.10}{-6.40}{0.250}{1.732}{-3/2,-2/2,-2/3,-2/4,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,1/0,1/1,1/3,2/1}{-3/2/-2/2,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-1/3,-2/4/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/3/1/3,1/0/1/1,1/1/2/1}{$16$ points ($21$)}
\tri{6.20}{-6.40}{2.000}{1.732}{0/0,0/1,0/2,0/3,0/4,1/0,1/1,1/2,1/3,2/0,2/1,2/2,3/0,3/1,4/0}{0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/0/4,0/3/1/2,0/3/1/3,0/4/1/3,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/1/3,1/2/2/1,1/2/2/2,1/3/2/2,2/0/2/1,2/0/3/0,2/1/2/2,2/1/3/0,2/1/3/1,2/2/3/1,3/0/3/1,3/0/4/0,3/1/4/0}{$15$ points ($16$)}
\tri{9.30}{-6.40}{-1.000}{2.165}{-4/2,-4/3,-3/2,-3/3,-2/2,-2/3,-2/4,-2/5,-1/1,-1/2,-1/3,-1/4,0/0,0/1,1/0}{-4/2/-4/3,-4/2/-3/2,-4/3/-3/2,-4/3/-3/3,-3/2/-3/3,-3/2/-2/2,-3/3/-2/2,-3/3/-2/3,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-2/5,-2/4/-1/3,-2/4/-1/4,-2/5/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/3/-1/4,0/0/0/1,0/0/1/0,0/1/1/0}{$15$ points ($19$)}
\tri{12.40}{-6.40}{0.750}{1.732}{-2/1,-2/3,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,1/0,1/1,1/2,2/0,2/2}{-2/1/-1/1,-2/3/-1/2,-2/3/-1/3,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/0,1/2/2/2}{$15$ points ($21$)}
\tri{0.00}{-9.60}{1.500}{2.165}{-2/4,-1/2,-1/3,-1/5,0/0,0/1,0/2,0/3,1/1,1/2,1/3,1/4,2/1,2/2,3/0}{-2/4/-1/3,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/0/2,-1/3/0/3,0/0/0/1,0/1/0/2,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,0/3/1/3,1/1/1/2,1/1/2/1,1/2/1/3,1/2/2/1,1/2/2/2,1/3/1/4,1/3/2/2,2/1/2/2,2/1/3/0}{$15$ points ($21$)}
\gon{3.10}{-9.60}{14}{1}{$15$ points}
\tri{6.20}{-9.60}{0.500}{1.732}{-3/2,-2/3,-2/4,-1/1,-1/2,-1/3,-1/4,0/0,0/1,0/2,0/3,1/0,1/1,2/2}{-2/3/-2/4,-2/3/-1/2,-2/3/-1/3,-2/4/-1/3,-2/4/-1/4,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/-1/4,-1/3/0/2,-1/3/0/3,-1/4/0/3,0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,1/0/1/1}{$14$ points ($25$)}
\squ{9.30}{-9.60}{1.500}{1.500}{0/0,0/1,0/2,1/0,1/1,1/2,1/3,2/0,2/1,2/2,2/3,3/0,3/1,3/2}{0/0/0/1,0/0/1/0,0/1/0/2,0/1/1/1,0/2/1/2,1/0/1/1,1/0/2/0,1/1/1/2,1/1/2/1,1/2/1/3,1/2/2/2,1/3/2/3,2/0/2/1,2/0/3/0,2/1/2/2,2/1/3/1,2/2/2/3,2/2/3/2,3/0/3/1,3/1/3/2}{$14$ points ($13$)}
\gon{12.40}{-9.60}{13}{1}{$14$ points}
\end{tikzpicture}
\caption{The $20$ sets of the Main Theorem. Segments join the points at the shortest distance. For a piece of a lattice, the number in parentheses is the largest squared distance if the shortest distance is $1$. The other squared distances are
$1,3,4,7,9,12,13$ in the triangular lattice and $1,2,4,5,8,9,10$ in the square lattice.}\label{fig:max}
\end{figure}

Conversely, every subset of these sets has at most $8$ distances. So the sets with a given number of points can be counted. Pictures of all of them are in \cell{k8-7-8}{columns $7$ and $8$} of an \tabl{}{interactive table} \cite{FD}, in the rows for $14$ to $19$ points. A column of this table stands
for the number of distances, and a row for the number of points.

\begin{theorem}[computer-assisted]\label{thm:14}
Up to similarity there are exactly $1{,}990$ sets $X$ in the plane with $|X|=14$ and $\Delta(X)\le8$. Of these, $1{,}906$ have $\Delta(X)=8$, $84$ have $\Delta(X)=7$, and none has $\Delta(X)\le6$.
\end{theorem}

\begin{theorem}[computer-assisted]\label{thm:more}
Up to similarity there are exactly $588$, $139$, $27$, $5$ and $1$ sets $X$ in the plane with $\Delta(X)\le8$ and $|X|=15$, $16$, $17$, $18$ and $19$, respectively, and there is none with $|X|=20$.
\end{theorem}

Table~\ref{tab:types} shows what these sets are. All but $60$ of the $2{,}750$ sets are pieces of the triangular lattice. They are listed with exact coordinates in \gfile{fourteen-points/sets.json}{sets.json}. Parts of this were known: the sets with $7$ distances are in \cite{G7}, and those with $18$ and $19$ points are in \cite{G8}. The proof in this paper finds them again.

\begin{table}[t]
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
number of points & $14$ & $15$ & $16$ & $17$ & $18$ & $19$\\
\midrule
\emph{$7$ distances} & \cell{n14d7}{$84$} & \cell{n15d7}{$16$} & \cell{n16d7}{$2$}\\
pieces of the triangular lattice, squared distances up to $13$ & $81$ & $15$ & $2$\\
$\Rc{13}$ & $1$\\
$R_{14}$ & $1$\\
$R_{15}$ and its subsets & $1$ & $1$\\
\midrule
\emph{$8$ distances} & \cell{n14d8}{$1{,}906$} & \cell{n15d8}{$572$} & \cell{n16d8}{$137$} & \cell{n17d8}{$27$} & \cell{n18d8}{$5$} & \cell{n19d8}{$1$}\\
pieces of the triangular lattice, squared distances up to $16$ & $1{,}425$ & $487$ & $127$ & $26$ & $5$ & $1$\\
\phantom{pieces of the triangular lattice, squared distances} up to $19$ & $363$ & $63$ & $6$\\
\phantom{pieces of the triangular lattice, squared distances} up to $21$ & $76$ & $11$ & $1$\\
\phantom{pieces of the triangular lattice, squared distances} up to $25$ & $1$\\
piece of the square lattice & $1$\\
$\Rc{14}$ and its subsets & $1$ & $1$\\
$\Rc{15}$ and its subsets & $7$ & $1$ & $1$\\
$R_{16}$ and its subsets & $8$ & $1$ & $1$\\
$R_{17}$ and its subsets & $24$ & $8$ & $1$ & $1$\\
\midrule
together & $1{,}990$ & $588$ & $139$ & $27$ & $5$ & $1$\\
\bottomrule
\end{tabular}
\medskip
\caption{The sets of at least $14$ points with at most $8$ distances, up to similarity. In the rows for $\Rc{14}$ and $\Rc{15}$ the sets contain the centre. The numbers in the rows \emph{$7$ distances} and \emph{$8$ distances} are links to the entries of the \tabl{\#k8-7-8}{interactive table} \cite{FD} that show these sets.}\label{tab:types}
\end{table}

Lists like these are useful for sets with more distances. Suppose that a few points of a set $X$ meet all pairs at the largest distance, which means that each of these pairs contains one of them. If we remove them, the other points have fewer distances. If we repeat this and still have $14$ points when only $8$ distances are left,
we know these $14$ points by Theorem~\ref{thm:14}. Then the next theorem bounds the size of $X$. This is how $g(9)=21$, $g(10)=24$ and $g(11)=27$ are proved in \cite{B}.

\begin{theorem}[computer-assisted]\label{thm:ext}
Let $X$ be a finite set in the plane that contains a set $S$ with $|S|=14$ and $\Delta(S)\le8$. If $\Delta(X)\le9$, $10$, $11$, $12$ or $13$, then $|X|\le21$, $24$, $27$, $27$ or $31$, respectively. All these bounds are attained.
\end{theorem}

Figure~\ref{fig:ext} shows sets that attain the bounds.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\newcommand{\at}[2]{({.5*(#1+.5*#2)},{.5*.8660254*#2})}
\begin{scope}
  \foreach \a/\b/\c/\d in {-2/0/-2/1,-2/0/-1/-1,-2/0/-1/0,-2/1/-2/2,-2/1/-1/0,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-1/2,-2/3/-1/3,-1/-1/-1/0,-1/-1/0/-2,-1/-1/0/-1,-1/0/-1/1,-1/0/0/-1,-1/0/0/0,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/0/2,-1/3/0/3,0/-2/0/-1,0/-2/1/-2,0/-1/0/0,0/-1/1/-2,0/-1/1/-1,0/0/0/1,0/0/1/-1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/0/3,0/2/1/1,0/2/1/2,0/3/1/2,1/-2/1/-1,1/-2/2/-2,1/-1/1/0,1/-1/2/-2,1/-1/2/-1,1/0/1/1,1/0/2/-1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/2/1,2/-2/2/-1,2/-2/3/-2,2/-1/2/0,2/-1/3/-2,2/-1/3/-1,2/0/2/1,2/0/3/-1,2/0/3/0,2/1/3/0,3/-2/3/-1,3/-1/3/0} {\draw[line width=.5pt,black!50] \at{\a}{\b} -- \at{\c}{\d};}
  \draw[dashed,line width=.8pt] \at{-1}{-1} -- \at{3}{-1} -- \at{-1}{3} -- cycle;
  \foreach \a/\b in {-2/1,-2/2,-1/-1,-1/0,-1/1,-1/2,-1/3,0/-1,0/0,0/1,0/2,1/-2,1/-1,1/0,1/1,1/2,2/-2,2/-1,2/0,2/1,3/-1} {\fill \at{\a}{\b} circle (2pt);}
  \foreach \a/\b in {-2/0,0/3,3/-2} {\filldraw[fill=black!35,line width=.5pt] \at{\a}{\b} circle (2.4pt);}
  \foreach \a/\b in {-2/3,0/-2,3/0} {\filldraw[fill=white,line width=.5pt] \at{\a}{\b} circle (2.4pt);}
\end{scope}
\begin{scope}[shift={(6.2,0)}]
  \foreach \a/\b/\c/\d in {-3/1/-3/2,-3/1/-2/0,-3/1/-2/1,-3/2/-2/1,-3/2/-2/2,-2/-1/-2/0,-2/-1/-1/-2,-2/-1/-1/-1,-2/0/-2/1,-2/0/-1/-1,-2/0/-1/0,-2/1/-2/2,-2/1/-1/0,-2/1/-1/1,-2/2/-2/3,-2/2/-1/1,-2/2/-1/2,-2/3/-1/2,-2/3/-1/3,-1/-2/-1/-1,-1/-2/0/-2,-1/-1/-1/0,-1/-1/0/-2,-1/-1/0/-1,-1/0/-1/1,-1/0/0/-1,-1/0/0/0,-1/1/-1/2,-1/1/0/0,-1/1/0/1,-1/2/-1/3,-1/2/0/1,-1/2/0/2,-1/3/0/2,0/-2/0/-1,0/-2/1/-3,0/-2/1/-2,0/-1/0/0,0/-1/1/-2,0/-1/1/-1,0/0/0/1,0/0/1/-1,0/0/1/0,0/1/0/2,0/1/1/0,0/1/1/1,0/2/1/1,0/2/1/2,1/-3/1/-2,1/-3/2/-3,1/-2/1/-1,1/-2/2/-3,1/-2/2/-2,1/-1/1/0,1/-1/2/-2,1/-1/2/-1,1/0/1/1,1/0/2/-1,1/0/2/0,1/1/1/2,1/1/2/0,1/1/2/1,1/2/2/1,2/-3/2/-2,2/-2/2/-1,2/-2/3/-2,2/-1/2/0,2/-1/3/-2,2/-1/3/-1,2/0/2/1,2/0/3/-1,3/-2/3/-1} {\draw[line width=.5pt,black!50] \at{\a}{\b} -- \at{\c}{\d};}
  \foreach \a/\b in {-2/0,-2/1,-2/2,-1/-1,-1/0,-1/1,-1/2,0/-2,0/-1,0/0,0/1,0/2,1/-2,1/-1,1/0,1/1,2/-2,2/-1,2/0} {\fill \at{\a}{\b} circle (2pt);}
  \foreach \a/\b in {-3/1,-3/2,-2/-1,-2/3,-1/-2,-1/3,1/-3,1/2,2/-3,2/1,3/-2,3/-1} {\filldraw[fill=white,line width=.5pt] \at{\a}{\b} circle (2.4pt);}
\end{scope}
\end{tikzpicture}
\caption{Sets that attain the bounds of Theorem~\ref{thm:ext}. On the left, the $21$ black points have $9$ distances. They are the lattice points nearest to the centre of a lattice triangle. Together with the $3$ grey points they have $10$ distances, and together
with the $3$ grey and the $3$ white points they have $11$ distances. The $15$ points in the dashed triangle have $8$ distances. On the right, the $31$ points have $13$ distances. They are the lattice points nearest to a lattice point. The $19$ black ones have $8$ distances.}\label{fig:ext}
\end{figure}

The proof of Theorem~\ref{thm:14} uses a similar list of smaller sets.

\begin{theorem}[computer-assisted]\label{thm:11}
Up to similarity there are exactly $2{,}162$ sets $X$ in the plane with $|X|=11$ and $\Delta(X)\le7$. Of these, $2{,}094$ have $\Delta(X)=7$, $64$ have $\Delta(X)=6$, $4$ have $\Delta(X)=5$, and none has $\Delta(X)\le4$.
\end{theorem}

We found this list in December 2026 \cite{E11}. Section~\ref{sec:eleven} gives a new proof, whose programs were written separately. In the \tabl{\#k7-5-7}{interactive table} these sets are in the row for $11$ points, in columns \cell{n11d5}{$5$}, \cell{n11d6}{$6$} and \cell{n11d7}{$7$}.

\subsection*{Overview of the proof}
Let $X$ be a set in the plane with $|X|=14$ and $\Delta(X)\le8$. Figure~\ref{fig:flow} shows the steps of the proof.

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={font=\footnotesize,align=center,execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thickmuskip=5mu\relax}},box/.style={draw,rounded corners=2pt,inner sep=4pt,text width=5.6cm},wide/.style={draw,rounded corners=2pt,inner sep=4pt,text width=8.4cm},>=stealth]
\node[wide] (X) at (0,0) {$X$ is a set with $|X|=14$ and $\Delta(X)\le8$.};
\node[box] (A) at (-3.45,-1.5) {\textbf{Case 1} (Section~\ref{sec:cases}).\\ Some $11$ points of $X$\\ have at most $7$ distances.};
\node[box] (B) at (3.45,-1.5) {\textbf{Case 2} (Section~\ref{sec:cases}).\\ Every $11$ points of $X$\\ have $8$ distances.};
\node[box] (A2) at (-3.45,-3.45) {There are $2{,}162$ sets of $11$ points\\ with at most $7$ distances\\ (Theorem~\ref{thm:11}, Section~\ref{sec:eleven}).};
\node[box] (B2) at (3.45,-3.35) {$K$: the $m$ points of $X$ on a pair at the largest distance, $7\le m\le14$. There are $1{,}093$ patterns (Section~\ref{sec:patterns}).};
\node[box] (B3) at (3.45,-5.25) {$1{,}089$ patterns leave $8{,}887$ sets $K$ (Section~\ref{sec:sets}), and $4$ patterns belong to regular polygons (Section~\ref{sec:special}).};
\node[box] (A4) at (-3.45,-5.35) {Add $3$ points (Section~\ref{sec:add}):\\ $1{,}958$ sets $X$.};
\node[box] (B4) at (3.45,-7.0) {Add $14-m$ points (Section~\ref{sec:add}):\\ $32$ sets $X$, and all of them\\ are subsets of $R_{16}$ or $R_{17}$.};
\node[wide] (T) at (0,-8.55) {\textbf{Theorem~\ref{thm:14}:} there are $1{,}990$ sets of $14$ points.};
\node[box] (U) at (-3.45,-10.1) {Add one point at a time: Theorem~\ref{thm:more}\\ and the Main Theorem (Section~\ref{sec:proofs}).};
\node[box] (V) at (3.45,-10.1) {Add as many points as possible:\\ Theorem~\ref{thm:ext} (Section~\ref{sec:proofs}).};
\draw[->] (X) -- (A); \draw[->] (X) -- (B); \draw[->] (A) -- (A2); \draw[->] (A2) -- (A4); \draw[->] (A4) -- (T); \draw[->] (B) -- (B2); \draw[->] (B2) -- (B3); \draw[->] (B3) -- (B4); \draw[->] (B4) -- (T); \draw[->] (T) -- (U); \draw[->] (T) -- (V);
\end{tikzpicture}
\caption{The steps of the proof.}\label{fig:flow}
\end{figure}

In Case 1 some $11$ points of $X$ have at most $7$ distances. We know these $11$ points by Theorem~\ref{thm:11}, and a program finds all ways to add $3$ points.

In Case 2 every $11$ points of $X$ have $8$ distances. Let $K$ be the set of the points of $X$ that are at the largest distance from some other point of $X$. Then $K$ has at least $7$ points, and they are vertices of a convex polygon. Its \emph{pattern} says which distances in $K$
are equal, and which of two different ones is the larger one. We show that there are $1{,}093$ possible patterns. For each of them the squared distances satisfy polynomial equations that depend only on the pattern. For $37$ patterns these equations have no solutions, and for $878$ patterns they have finitely many. For $174$ patterns
the solutions form a curve, so the equations alone do not give a finite list. We show that only finitely many sets $K$ with these patterns leave room for the other points of $X$. The remaining $4$ patterns belong to regular polygons, and we treat them separately. So $K$ is one of finitely many known sets, and the program finds all ways to add the other points.

Theorem~\ref{thm:more} follows from Theorem~\ref{thm:14} if one point is added at a time, and the Main Theorem and Theorem~\ref{thm:ext} follow from these lists. Section~\ref{sec:rigid} shows that all these sets are infinitesimally rigid.

We have not pursued sets of $13$ points. There $K$ can have as few as $5$ points, and the program that adds points does not apply to all patterns any more.

\subsection*{The computations}
Most steps of the proof are computations. A search has to decide again and again whether two numbers are equal. Wherever the proof depends on such an equality, it is proved in exact arithmetic. Other comparisons are made with intervals that have rigorous error bounds. The results of the programs that search for patterns, of the SAT solver and of the computer algebra
system have certificates, and other programs check them. So these programs need not be trusted. Section~\ref{sec:checks} says what a reader has to trust. The folder \gdir{fourteen-points}{fourteen-points} of our repository has an overview of all programs, data and logs, and the script
\gfile{fourteen-points/run.sh}{run.sh} repeats the whole computation.

\section{Adding points to a known set}\label{sec:add}
Let $K=\{p_0,\dots,p_{m-1}\}$ be a set of $m$ points that are not on a line, and let $b\ge0$ be an integer with $m\ge2b+2$. We look for all sets $X\supset K$ such that at most $b$ distances of $X$ do not occur in $K$. We call the distances of $K$ \emph{old} and the other
distances of $X$ \emph{new}. This section describes an exact search for the sets $X$, which is used in all parts of the proof. The program is \gfile{seven-distances/eleven-check/frame.py}{frame.py}.

Intervals with rigorous error bounds can show that two numbers are different, but they cannot show that two numbers are equal. The search treats two distances as equal if their intervals overlap. So it may find too many sets, but this does not make it lose a set. At the places where a
wrong equality could make it lose a set, and at the end, when the sets that were found are identified, the equalities are decided in exact arithmetic.

\run{The data.} The squared distances $x_1,x_2,\dots$ of $K$ are given as elements of a real number field $F$. Choose three points $p_o,p_u,p_v$ of $K$ that are not on a line. In the coordinates that belong to the origin $p_o$ and the basis $p_u-p_o$, $p_v-p_o$, all points of $K$
have coordinates in $F$. They are computed, and it is checked that the points with these coordinates have the given squared distances. So $K$ is known exactly, and these coordinates are used wherever an equality is decided. The search itself uses orthonormal coordinates, in which distances and intersections of circles are easy to compute. In general the orthonormal coordinates of the points~$p_i$ are not in $F$, because they contain further square roots. So for them we only have intervals.

\run{Definitions.} Let $q\in X\setminus K$, and consider the distances from $q$ to the points $p_0,\dots,p_{2b+1}$. The numbering of $K$ is arbitrary, so any other $2b+2$ points of $K$ would do as well. At most $b$ different new distances occur among these $2b+2$ distances. So two of the $2b+2$ points have old distances to $q$, or three of them have the same new distance to $q$. In both cases $q$
satisfies two conditions, each of the form $|qp_i|^2=x_r$ or $|qp_i|=|qp_j|$. In the first case the two conditions have at most two solutions, and if there are two, they are mirror images of each other. In the second case the solution is the centre of the circle through the three points. We call
two such conditions, together with one of their solutions, a \emph{definition} of this solution. There are finitely many definitions. For each of them we compute a box, that is, a product of two intervals, that contains the solution, and an interval for the distance of the two solutions of the
conditions.

\run{Counting new distances.} With intervals we get a lower bound for the number of new distances between given points. The program goes through the distances in question one after the other. It leaves out a distance if its interval meets the interval of an old distance. If the interval meets one of
the groups that were formed before, it is put into this group, and the group is replaced by an interval that contains both. Otherwise the interval starts a new group. A distance whose interval starts a group is new, and it is different from the distances that started the earlier groups, because those
lie in the earlier groups. So there are at least as many new distances as groups, even if a group contains different distances. When another point is added to a choice of points, the groups that were found before take the place of the single distances. Each of them contains a new distance, so the
argument is still valid.

\run{Exact decisions.} A definition of $q$ is dropped if the intervals show that $q$ has more than $b$ new distances to $K$. In some parts of the proof it is known that the largest distance $D$ of $X$ is the largest distance of $K$, and that it does not occur at the points of $X\setminus K$. Then we do not
need conditions $|qp_i|^2=x_r$ with this distance, and a definition is also dropped if the intervals show that $q$ has a larger distance than $D$ to some point of $K$. The following questions are decided exactly.
\begin{itemize}
\item[(E1)] If the interval for the area of a triangle $p_ip_jp_l$ contains $0$, we show by computation in $F$ that the three points are on a line, or, if $D$ is known, we show with intervals that the radius of the circle through them is larger than $D$. In both cases no point of $X$ is the centre of
a circle through the three points.
\item[(E2)] If the intervals do not show whether two circles meet, or a circle and a line, we show by computation in $F$ that they touch. Then there is only one solution.
\item[(E3)] If the interval for the distance of $q$ and a point $p_a$ of $K$ contains $0$, we show that $q=p_a$, and the definition is dropped. For this we check that $p_a$ satisfies both conditions exactly. This is enough if the conditions have only one solution. If they have two, we also check that the two solutions are farther from each other than $q$ is from $p_a$.
\item[(E4)] Definitions whose boxes meet are put together, and their boxes are replaced by one box that contains them. At the end the boxes are pairwise disjoint. For each box we compute a point $c$ whose coordinates are in $F$, or in a quadratic extension of $F$. We check that $c$ satisfies all
conditions of all definitions in the box exactly. If the conditions of such a definition have two solutions, we also check that these are farther from each other than the diameter of a box that contains $c$ and the box of the definitions. So $c$ is the solution that the definition means, and all definitions in the
box define the same point $c$.
\end{itemize}
If one of these checks failed, the program would stop with an error. This did not happen for any of the sets $K$ in this paper.

\run{The choice of the points.} By (E4) every point of $X\setminus K$ is the point $c$ of a box, and different points are in different boxes. If $X$ has a given number of points, the program goes through all choices of the right number of boxes. It computes intervals for the distances between the points and
from the points to $K$, and counts the groups of new distances. A choice is dropped if there are more than $b$ groups, because then there are more than $b$ new distances. All sets $X$ are among the choices that remain.

\run{The comparison.} For each choice that remains, the set $Y$ that consists of $K$ and the chosen points is proved to be similar to a set $Y'$ that is known, either a set in one of our lists, or a set of vertices of a regular polygon, possibly with the centre. All chosen points that occur here have
coordinates in $F$, so all squared distances of $Y$ are in $F$, and it is decided exactly which of them are equal. The program finds a numbering of the points of $Y'$ for which two pairs of points have equal distances in $Y'$ if and only if the corresponding pairs have equal distances in $Y$. Then it shows for
every distance that the ratio of its square to the square of a fixed distance is the same number in $Y$ and in $Y'$. Both numbers are roots of the same irreducible polynomial over $\Q$, and the intervals show that they are the same root. So $Y$ is similar to $Y'$.

\section{Two cases}\label{sec:cases}
Let $X$ be a set in the plane with $|X|=14$ and $\Delta(X)\le8$.

\run{Case 1.} In this case some $11$ points of $X$ have at most $7$ distances.

\begin{proposition}[computer-assisted]\label{prop:case1}
In Case 1, $X$ is similar to one of $1{,}958$ sets, namely the $84$ sets with $7$ distances in Table~\ref{tab:types} and the $1{,}874$ sets with $8$ distances in this table that are not subsets of $R_{16}$ or $R_{17}$.
\end{proposition}
\begin{proof}
Let $K\subset X$ with $|K|=11$ and $\Delta(K)\le7$. By Theorem~\ref{thm:11}, $K$ is similar to one of $2{,}162$ sets, and $\Delta(K)\ge5$. So at most $3$ distances of $X$ do not occur in $K$, and $11\ge2\cdot3+2$. For each of the $2{,}162$ sets $K$ we find all sets $X\supset K$ of $14$ points as in Section~\ref{sec:add}. The
program \gfile{eight-distances/ranks-check/extend.py}{extend.py} finds at most $20$ further points for each $K$. Altogether there are $179{,}303$ ways to choose $3$ of them, and each of the sets $X$ is proved to be similar to one of the $1{,}958$ sets. All of these occur.
\end{proof}

\run{Case 2.} In this case every $11$ points of $X$ have $8$ distances. Let $D$ be the largest distance of $X$, let $K$ be the set of all points of $X$ that are at distance $D$ from some other point of $X$, and let $m$ be the number of points of $K$. We say that some points \emph{meet} a pair of points if one of
them belongs to the pair.

\begin{lemma}\label{lem:K}
In Case 2 the following statements hold.
\begin{enumerate}
\item The points of $K$ are the vertices of a strictly convex polygon, and every point of $K$ is at distance $D$ from some other point of $K$.
\item No $3$ points meet all pairs of points of $K$ at distance $D$.
\item If $m\ge11$ and $d$ is one of the $8$ distances of $X$, then no $m-11$ points meet all pairs of points of $K$ at distance $d$.
\item We have $7\le m\le14$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $|pq|=D$. Then $X$ lies in the closed disc of radius $D$ with centre $q$, and $p$ is on its boundary. So $p$ is not a convex combination of other points of $X$, and it is a vertex of $\conv X$. Hence $K$ consists of vertices of $\conv X$. The second statement is clear from the definition of~$K$.

(2) If $3$ points met all pairs at distance $D$, the other $11$ points of $X$ would have at most $7$ distances.

(3) If we remove $m-11$ points from $K$, the remaining $11$ points have $8$ distances. So one of their pairs is at distance $d$.

(4) Any two pairs at distance $D$ have a common point, or their segments cross. Otherwise the four points would be the vertices of a convex quadrilateral in which the two pairs are opposite sides. The diagonals are together longer than two opposite sides, so one of them would be longer than $D$. Now suppose that $m\le6$.
For a pair $p,q$ at distance $D$ consider the numbers of points of $K$ on the two sides of the line $pq$, and choose a pair and a side for which this number $s$ is as small as possible. If $s\le1$, then every other pair at distance $D$ contains $p$ or $q$ or the point on this side, so at most $3$ points meet all pairs at distance $D$. If $s\ge2$,
then $m=6$, and each pair at distance $D$ consists of two opposite vertices of the hexagon $K$. So $3$ consecutive vertices meet all pairs at distance $D$. Both contradict~(2).
\end{proof}

\section{The patterns}\label{sec:patterns}
Let $p_0,\dots,p_{m-1}$ be the vertices of a strictly convex polygon, in cyclic order. The \emph{pattern} of these points says, for any two of their pairs, whether the distances are equal, and if they are not, which of them is larger. If $k$ different distances occur, we write a pattern as a list of \emph{ranks}. The pair
$p_i,p_j$ has rank $r$ if its distance is the $r$-th smallest one. For example, in a square the pairs $01,02,03,12,13,23$ have the ranks $1,2,1,1,2,1$. We do not distinguish between patterns that differ by a rotation or reflection of the numbering.

\begin{proposition}[computer-assisted]\label{prop:patterns}
Let $7\le m\le14$, and let $p_0,\dots,p_{m-1}$ be the vertices of a strictly convex polygon, in cyclic order, whose distances are among $d_1<\dots<d_8$. Suppose that the following conditions hold.
\begin{enumerate}
\item Every one of the points is at distance $d_8$ from another one.
\item No $3$ of the points meet all pairs at distance $d_8$.
\item If $m\ge11$ and $1\le r\le8$, then no $m-11$ of the points meet all pairs at distance $d_r$.
\end{enumerate}
Then the pattern of the points is one of $1{,}093$ patterns in our lists. There are $113$, $445$, $175$, $150$, $82$, $69$, $41$ and $18$ patterns for $m=7,8,\dots,14$.
\end{proposition}

By Lemma~\ref{lem:K} the set $K$ of Case 2 has one of these patterns. The lists are in the folder \gdir{eight-distances/ranks-check/patterns}{patterns}. The proof of the proposition uses two simple necessary conditions.

\run{Quadrilaterals.} The two diagonals of a convex quadrilateral are together longer than two opposite sides. So if $e$ and $f$ are the lengths of the diagonals, and $s$ and $t$ those of two opposite sides, we do not have $e\le s$ and $f\le t$.

\run{Determinants.} For any four points in the plane the three difference vectors from one of them to the others are linearly dependent, so their Gram determinant $G$ is $0$. We write $G$ in terms of the squared distances. Let $y_1>0$ be the smallest of the squared distances that we consider, and let $y_2,y_3,\dots$ be the
differences between each of them and the next larger one. Then the squared distances are $y_1$, $y_1+y_2$, $y_1+y_2+y_3$ and so on, and $G$ is a homogeneous polynomial of degree $3$ in $y_1,y_2,\dots$ with rational coefficients. If $G=pf$, where the coefficients of $f$ all have the same sign and $f$ has a term that contains only $y_1$, then
$f\ne0$, and so $p=0$. Here is an example.
Suppose that in $p_0,\dots,p_3$ five of the distances are equal, with square $y_1$, and that the sixth one is larger, with square $y_1+y_2$. Then $G$ is a multiple of $y_1(y_1+y_2)(2y_1-y_2)$, so $2y_1-y_2=0$. In fact, the four points form two equilateral triangles with a common side, and the square of the sixth distance is $3y_1$. Now suppose that there are
four more points, in which five of the distances have the same square $y_1$ and the sixth one has the square $y_1+y_2+y_3$. Then $2y_1-y_2-y_3=0$. The difference of the two equations is $y_3=0$, so the two long distances are equal.

In general we use sums $h=\sum_ic_iM_ip_i$, where the $c_i$ are rational numbers, the $M_i$ are monomials, and each $p_i$ is such a factor, or $G$ itself, for some choice of four points. Then $h=0$. But if $h$ has no negative coefficient, and if it has a term with a positive coefficient in which only $y_j$ with $y_j>0$ occur, then $h>0$. This contradiction
excludes all patterns in which the pairs in question have the same order of their distances. Two neighbouring distances may even be equal in this order, as long as the differences $y_j$ in this one term are positive.

\begin{proof}[Proof of Proposition~\ref{prop:patterns}]
Our certificate is a list of $26{,}213$ sums $h$ as above, each with its terms $c_iM_ip_i$ and with the places in the polygon where it is used. The program \gfile{seven-distances/eleven-check/check_patterns.py}{check\_patterns.py}, which needs only the standard library of Python, multiplies out the factorisations $G=pf$ and the sums $h$ in rational numbers, and checks that
the coefficients of $h$ are as described. Then it writes a formula of propositional logic, a list of clauses. Its variables are the statements $|p_ip_j|\le d_r$. The formula says that the conditions (1), (2), (3) and the condition on quadrilaterals hold, that none of the sums $h$ gives a contradiction at the places that are
listed, or at their images under rotations and reflections, and that the pattern is not in our lists. The SAT solver CaDiCaL \cite{Cad} shows that this formula cannot be satisfied, and it writes a proof in the format LRAT \cite{LRAT}. The short program \gfile{seven-distances/eleven-check/lrat.cpp}{lrat.cpp} checks this proof step by step. For $m=7,\dots,14$ the proofs
have $15{,}230{,}955$ steps together.
\end{proof}

So the proposition does not depend on the program that has found the patterns and the sums $h$, nor on the SAT solver. We found them with a search that uses a SAT solver and linear programming. The solver proposes an order of the distances that satisfies all conditions that are known so far, and the linear program looks for a sum $h$ that excludes it
(\gfile{seven-distances/eleven-check/ranks_sat.py}{ranks\_sat.py}, \gfile{seven-distances/eleven-check/ranks_proof.py}{ranks\_proof.py}).

\section{From the patterns to the sets}\label{sec:sets}
Let $X$ be as in Case 2, and let $K$ be the set of its points on a pair at the largest distance $D$. We scale $X$ so that $D=1$. By Lemma~\ref{lem:K} and Proposition~\ref{prop:patterns}, $K$ has one of $1{,}093$ patterns. Four of them are the patterns of $R_7$, $R_8$, $R_9$ and $R_9$ without a vertex. These four have $3$ or $4$
distances, and we treat them in Section~\ref{sec:special}. The other $1{,}089$ patterns have at least $5$ distances.

\begin{proposition}[computer-assisted]\label{prop:sets}
If $K$ does not have the pattern of $R_7$, $R_8$, $R_9$ or $R_9$ without a vertex, then $X$ is similar to one of the $32$ sets of $14$ points in Table~\ref{tab:types} that are subsets of $R_{16}$ or $R_{17}$.
\end{proposition}

The rest of this section is the proof. Let $x_1<x_2<\dots<x_k=1$ be the squares of the $k$ distances in $K$, and let $b=8-k$. Then at most $b$ distances of $X$ do not occur in $K$. We have $m\ge2b+2$ for all $1{,}089$ patterns, and no three points of $K$ are on a line. So if we know $K$, we can find $X$ with the search of Section~\ref{sec:add}.
No point of $X\setminus K$ is at distance $1$ from a point of $X$, so this is the situation in which the largest distance $D$ is known. Table~\ref{tab:patterns} shows the results. The main program is \gfile{seven-distances/eleven-check/solve.py}{solve.py}.

\begin{table}[t]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$m$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & together\\
\midrule
patterns & $113$ & $445$ & $175$ & $150$ & $82$ & $69$ & $41$ & $18$ & $1{,}093$\\
\quad treated in Section~\ref{sec:special} & $1$ & $2$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4$\\
\quad without solutions & $1$ & $36$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $37$\\
\quad with finitely many solutions & $29$ & $338$ & $154$ & $147$ & $82$ & $69$ & $41$ & $18$ & $878$\\
\quad with a curve of solutions & $82$ & $69$ & $20$ & $3$ & $0$ & $0$ & $0$ & $0$ & $174$\\
\midrule
sets $K$ from finitely many solutions & $29$ & $337$ & $154$ & $147$ & $82$ & $69$ & $41$ & $18$ & $877$\\
sets $K$ from curves & $3{,}139$ & $3{,}874$ & $781$ & $216$ & $0$ & $0$ & $0$ & $0$ & $8{,}010$\\
\midrule
sets $X$ & $0$ & $0$ & $0$ & $0$ & $0$ & $17$ & $7$ & $18$ & $42$\\
\bottomrule
\end{tabular}
\medskip
\caption{The patterns, the sets $K$ and the sets $X$. Section~\ref{sec:special} treats the patterns of $R_7$, $R_8$, $R_9$ and $R_9$ without a vertex. The $42$ sets $X$ are similar to $32$ different ones.}\label{tab:patterns}
\end{table}

\run{The equations.} For $1\le i,j<m$ let $g_{ij}=|p_0p_i|^2+|p_0p_j|^2-|p_ip_j|^2$, which is twice the inner product of $p_i-p_0$ and $p_j-p_0$. The pattern says which of the numbers $x_1,\dots,x_k$ these three squared distances are, so $g_{ij}$ is a linear polynomial in $x_1,\dots,x_{k-1}$ that depends only on the pattern. All $3\times3$ minors of the
matrix $(g_{ij})$ vanish, because $K$ is in the plane. (For $m\ge9$ we only use those minors whose rows and columns have two indices in common.) We call $x_i$, $x_i-1$ and $x_i-x_j$ with $i,j<k$ and $i\ne j$ the \emph{factors}. They are not $0$ for the sets $K$. So if a product of factors times a polynomial $B$ is a combination of the minors with polynomial coefficients, then $B$ vanishes for all sets $K$ with this pattern.

\run{No solutions.} For $37$ patterns a product of factors itself is a combination of the minors. So these patterns do not occur. The $37$ identities are in \gfile{fourteen-points/identities.json.gz}{identities.json.gz}, and the program \gfile{fourteen-points/identities.py}{identities.py}, which needs only the standard library of Python,
multiplies them out.

\run{Finitely many solutions.} For the other patterns let $I$ be the ideal of all polynomials $B$ such that a product of factors times $B$ is a combination of the minors. We compute a Gr\"obner basis of $I$ with \textsc{Singular} \cite{Sing}. For $878$ patterns $I$ has finitely many zeros. Then exact linear algebra in the finite-dimensional algebra
$\Q[x_1,\dots,x_{k-1}]/I$ gives all of them \cite{Rou}. It yields a linear form $u$ that takes different values at different zeros, the polynomial $\chi$ whose roots are these values, and the $x_i$ as rational functions of $u$. The number of zeros, which is the rank of the trace form of the algebra, is compared with the degree of $\chi$, so no zero is missed. The real
roots of $\chi$ are isolated with FLINT \cite{Arb}. So we get all zeros with $0<x_1<\dots<x_{k-1}<1$, as exact elements of a number field and as intervals with radius $10^{-40}$. A zero does not belong to a set $K$ if three points violate the triangle inequality or are on a line, and such zeros are left out. For the others the points of $K$ are computed, and it is
checked exactly that they are in the plane and have the given distances. The $878$ patterns give $877$ sets~$K$.

\run{Curves of solutions.} For the remaining $174$ patterns the zeros of $I$ are a curve, possibly with some isolated points. So the equations alone do not give us a finite list of sets $K$. We show that only finitely many sets $K$ with these patterns can occur in a set $X$ of $14$ points. Here $b\le2$. We also divide out the conditions that three points of $K$ are on a line. In other words, the
polynomials that express these conditions are added to the factors.

For this step we number the points of $K$ in another way, so that $p_0,p_1,p_2$ is a triangle with as few different distances as possible. Let $q\in X\setminus K$. Its distances to $p_0,\dots,p_{m-1}$ form a \emph{word} $w_0w_1\dots w_{m-1}$. The letter $w_j$ is the rank of $|qp_j|$ if this distance is old. This rank is less than $k$, because $D$ does not occur at $q$. The new distances get the letters $k,k+1,\dots$ in the order in which they appear in the word. For a word of length $j+1\ge3$ we consider the pairs $(K,q)$ in which $q$ has these distances to
$p_0,\dots,p_j$. In the variables $x_1,\dots,x_{k-1}$ and the squared new distances they are zeros of the ideal generated by $I$ and the $3\times3$ minors that belong to the points $p_0,p_1,p_2,p_i,q$ for $i\le j$. The program goes through the tree of all words and computes a Gr\"obner basis for each of them. If there are infinitely many zeros, it also divides out the conditions
that $p_0,p_1,p_2$ are on a line and that a new distance is $0$ or equal to another distance, and for a word with $m$ letters the factors once more. None of this happens in $X$. There are three cases.
\begin{itemize}
\item If there are no zeros, the branch ends.
\item If there are finitely many zeros, all of them are computed as above. The sets $K$ that occur in them are put on a list, and the branch ends.
\item If there are still infinitely many zeros, the word is extended by all possible letters $w_{j+1}$. If it already has $m$ letters, we call it \emph{generic}.
\end{itemize}
So if $K$ is not on the list, the words of all points of $X\setminus K$ are generic. There are generic words for $28$ of the $174$ patterns, and there are $31$ of them together. In each of them the first three letters belong to old distances, or they are equal. In the first case the distances from $q$ to $p_0$, $p_1$ and $p_2$ are known. In the second case $q$ is the centre of the circle through $p_0$, $p_1$ and $p_2$.
These three points are not on a line, so at most one point $q$ has a given generic word. For $27$ of the $28$ patterns we have $m=8$ and at most $3$ generic words, but $X\setminus K$ has $6$ points. For the last one we have $m=10$ and one generic word, but $X\setminus K$ has $4$ points. Therefore every $K$ that occurs in a set $X$ is on the list. The lists contain $8{,}010$ sets $K$. If a set $K$ comes from several branches, it has several exact descriptions. Then everything that is checked exactly is checked for each of them.

\run{Certificates.} The program \gfile{eight-distances/ranks-check/certify.py}{certify.py} computes all these Gr\"obner bases once more. For every element $B$ of a basis it gets from \textsc{Singular} an identity $PB=\sum_jT_jE_j$ with polynomials $T_j$. Here the $E_j$ are the equations, that is, the minors, and below the first level of a tree also the elements of the basis one level higher. The
polynomial $P$ is a product of factors that are not $0$ for the sets in question. The program multiplies out the identity with exact polynomial arithmetic in FLINT. So every $K$, and every pair $(K,q)$, is a zero of the basis. It also checks that no word is missing in the trees. For a basis with finitely many zeros, it checks that the matrices by which the variables
multiply on the algebra commute. This shows that the basis is a Gr\"obner basis \cite{Mou}, so the zeros that are computed from it are all its zeros. There are $2{,}735{,}104$ identities for $115{,}089$ ideals. Then the sets $K$ are computed from these bases, and the other points are added again. The results are the same, and so \textsc{Singular} need not be trusted.

\run{The other points.} For each of the $8{,}887$ sets $K$ the program finds all sets $X\supset K$ of $14$ points as in Section~\ref{sec:add}. Each of them is proved to be similar to a set of vertices of a regular polygon, possibly with the centre. In some of them $D$ also occurs at a point of $X\setminus K$. This is not possible in Case 2, so these sets are left out. There remain $42$ sets $X$, and they are similar to the $32$ sets in Proposition~\ref{prop:sets}. This completes the proof.\qed

\section{Regular polygons with 7, 8 and 9 vertices}\label{sec:special}
\begin{lemma}\label{lem:regular}
A strictly convex polygon with the pattern of $R_7$, $R_8$, $R_9$ or $R_9$ without a vertex is similar to this set.
\end{lemma}
\begin{proof}
Let $p_0,\dots,p_{m-1}$ be the vertices, and for $R_9$ without a vertex let the missing vertex be between $p_{m-1}$ and $p_0$. In the pattern all distances $|p_ip_{i+1}|$ with $0\le i\le m-2$ are equal, and so are all distances $|p_ip_{i+2}|$ with $0\le i\le m-3$. So the triangles $p_ip_{i+1}p_{i+2}$ are congruent, and two neighbouring ones are mirror images of each other in the perpendicular bisector of their common side. Hence they all have the same circumscribed circle. We may assume that its radius is $1$. The arcs from
$p_i$ to $p_{i+1}$ have the same length $\theta$. The arc from $p_{m-1}$ to $p_0$ has the length $2\pi-(m-1)\theta$. For $R_n$ we also have $|p_{m-1}p_0|=|p_0p_1|$, so this arc has length $\theta$ or $2\pi-\theta$. The second is impossible because $m>2$, so $m\theta=2\pi$. For $R_9$ without a vertex we have $m=8$ and
$|p_7p_0|=|p_0p_2|$, so the arc has length $2\theta$ or $2\pi-2\theta$. Again the second is impossible, so $9\theta=2\pi$.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:special}
In Case 2, $K$ is not similar to $R_7$, $R_8$, $R_9$ or $R_9$ without a vertex.
\end{proposition}
\begin{proof}
Suppose that it is. So $K$ consists of vertices $v_j$ of $R_n$ with $n\in\{7,8,9\}$. We scale $X$ so that $R_n$ has radius $1$ and $v_j$ is at the angle $2\pi j/n$, and we call its centre $O$. Let $d_1<\dots<d_k=D$ be the distances of $K$, so $k=3$ for $n=7$ and $k=4$ for $n=8,9$. Let $Q=X\setminus K$. At most $b=8-k$ distances of $X$ are
new, and $D$ does not occur at the points of $Q$. The set $Q$ has $7$, $6$, $5$ or $6$ points, in the order of the four cases.

Let $q\in Q$ and $q\ne O$. All perpendicular bisectors of two vertices of $R_n$ pass through $O$. So either $q$ is on an axis of $R_n$, or $q$ has $m$ different distances to $K$. In the second case $m\le(k-1)+b=7$. So $n=7$, and $q$ has the distances $d_1$, $d_2$ and $5$ new ones to $K$. At the signed distance $t$ from $O$ on an axis, $q$ has the squared distances
$1+t^2-2tc$ to the vertices, where $c$ runs through the cosines of the angles between the axis and the vertices.

\run{Some point $q\ne O$ of $Q$ has an old distance to $K$.} If $q$ is on an axis, there are finitely many positions of $q$ for each axis, each vertex and each of the distances $d_1,\dots,d_{k-1}$. If $q$ is not on an axis, $|qv_i|=d_1$ and $|qv_j|=d_2$ for some $i\ne j$, and we may assume that $i=0$.

\run{All points $q\ne O$ of $Q$ have only new distances to $K$.} Then all of them are on axes, and at most $b$ different distances occur between them and $K$.

Let $n=7$. Put $V(t)=\{1+t^2-2tc_i: i=0,1,2,3\}$ with $c_i=\cos(2\pi i/7)$. This set has $4$ elements, and there are at most $5$ new distances. If two of the points have $t\ne t'$, then $V(t)$ and $V(t')$ have at least $3$ common elements. So $1+t^2-2tc_i=1+t'^2-2t'c_j$ holds for three pairs $(i,j)$ with different $i$ and different $j$. Two of these
equations give $t'=st$ with $s=(c_i-c_l)/(c_j-c_g)$, and then $t(1-s^2)=2(c_i-sc_j)$. Here $s\ne1$, and $s=-1$ is impossible, since $c_i+c_j$ is never $0$. So there are finitely many $t$. If all points $q\ne O$ have the same $t$, there are at least $6$ of them, and they are vertices of a regular $7$-gon with radius $|t|$. Their three distances are $|t|d_1$, $|t|d_2$ and
$|t|D$, and none of them is equal to $D$. The squares of $4$ of the at most $5$ new distances are in $V(t)$. So at most one of the three distances is neither old nor has its square in $V(t)$. Hence $|t|d_1$ or $|t|d_2$ is $d_1$ or $d_2$, or its square is in $V(t)$. Again there are finitely many $t$.

Let $n=8$. On an axis through two vertices, $q$ has $5$ different distances to $K$, but $b=4$. So all points $q\ne O$ are on the other axes, where $c_i=\cos((2i+1)\pi/8)$, $i=0,1,2,3$, and the $4$ new distances are the square roots of the elements of $V(t)$, defined as before, for each of them. The largest and the smallest element of $V(t)$ differ by $4|t|c_0$. So $|t|$ is the same
for all these points, and they are at least $5$ vertices of a regular $8$-gon with radius $|t|$. Two of them are opposite to each other. Their distance $2|t|$ is $d_1$, $d_2$ or $d_3$, or its square is in $V(t)$. So there are finitely many $t$.

Let $n=9$. If $K=R_9$, $q$ has $5$ different distances to $K$, but $b=4$. So $Q$ has no point except $O$, a contradiction. If $K$ is $R_9$ without $v_0$, then $q$ has $5$ different distances to $K$ unless it is on the axis through $v_0$. On this axis $c_i=\cos(2\pi i/9)$, $i=1,2,3,4$. The set $V(t)$ contains the squares of all new distances, so it is the same for all points $q\ne O$. The gaps
between the cosines are about $0.59$, $0.67$ and $0.44$, from the largest to the smallest. So $V(t)$ determines $|t|$, and it also determines the sign of $t$, since the order of the gaps is reversed if the sign changes. So $Q$ has at most two points, a contradiction.

\run{The computation.} So up to the symmetries of $K$ there are finitely many possibilities for one point $q$ of $Q$. For $R_7$, $R_8$, $R_9$ and $R_9$ without a vertex the program \gfile{eight-distances/ranks-check/special.py}{special.py} finds $178$, $98$, $46$ and $368$ positions of $q$ in this way. The coordinates of $K$ are in the real subfield of a cyclotomic field,
and those of $q$ are in the same field or in a quadratic extension. So $K\cup\{q\}$ is known exactly. As we have seen, $q$ has at least $4$ different distances to $K$. At most $k-1$ of them are old, and $k-1$ is $2$ for $n=7$ and $3$ otherwise. So $\Delta(K\cup\{q\})\ge5$, and at most $3$ distances of $X$ do not occur in $K\cup\{q\}$. Since this set has $m+1\ge8$ points,
Section~\ref{sec:add} gives all possibilities for the other points of $Q$. In $78$, $44$, $19$ and $152$ cases $\Delta(K\cup\{q\})\le8$ and $D$ does not occur at $q$. In these cases at most $2$, $3$, $2$ and $3$ further points can be added. But $Q\setminus\{q\}$ has $6$, $5$, $4$ and $5$ points, a contradiction.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}
\begin{proof}[Proof of Theorem~\ref{thm:14}]
Let $|X|=14$ and $\Delta(X)\le8$. In Case 1, $X$ is similar to one of $1{,}958$ sets in Table~\ref{tab:types} by Proposition~\ref{prop:case1}. In Case 2, the set $K$ has one of the patterns of Proposition~\ref{prop:patterns}. By Lemma~\ref{lem:regular} and Proposition~\ref{prop:special} it does not have the pattern of $R_7$, $R_8$, $R_9$ or $R_9$ without
a vertex. So $X$ is similar to one of the $32$ sets of Proposition~\ref{prop:sets}. Therefore $X$ is similar to one of $1{,}958+32=1{,}990$ sets. Conversely, all these sets have the numbers of distances that the table says, and no two of them are similar by Proposition~\ref{prop:rigid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:more}]
A set of $n+1$ points with at most $8$ distances contains a set of $n$ points with at most $8$ distances. So for $n=14,15,\dots$ we take each set $K$ of $n$ points from our list, and we find all points $q$ with $\Delta(K\cup\{q\})\le8$. This is the search of Section~\ref{sec:add} with $b\le1$, because $\Delta(K)$ is $7$ or $8$. For $n=14,\dots,19$ there
are $8{,}354$, $1{,}993$, $361$, $48$, $4$ and $0$ pairs $(K,q)$. The sets $K\cup\{q\}$ are compared with each other as in Section~\ref{sec:add}. They form $588$, $139$, $27$, $5$, $1$ and $0$ similarity classes, and these are the sets in Table~\ref{tab:types} (\gfile{eight-distances/ranks-check/grow.py}{grow.py}).
\end{proof}

\begin{proof}[Proof of the Main Theorem]
By Theorems~\ref{thm:14} and~\ref{thm:more} every set of at least $14$ points with at most $8$ distances is similar to one of the $2{,}750$ sets in our lists. We call a set in the lists \emph{maximal} if it is not similar to a subset of a larger one. Every set in the lists is similar to a subset of a maximal one. If a set is not maximal, it is similar to a set that we get from a set in the
lists by removing one point, because all sets between the two are in the lists as well. So we remove one point from each set with more than $14$ points, in all ways, and mark the result in the lists. Exactly $20$ sets are not marked, and these are the sets in Figure~\ref{fig:max} (\gfile{fourteen-points/maximal.py}{maximal.py}).
\end{proof}

As a check, the same program forms all $22{,}862$ subsets with at least $14$ points of these $20$ sets. Up to similarity they are $1{,}990$, $588$, $139$, $27$, $5$ and $1$ sets with $14,\dots,19$ points.

\begin{proof}[Proof of Theorem~\ref{thm:ext}]
Let $9\le k\le13$ and $\Delta(X)\le k$, and let $S\subset X$ with $|S|=14$ and $\Delta(S)\le8$. Then $S$ is similar to one of the $1{,}990$ sets of Theorem~\ref{thm:14}, and $\Delta(S)$ is $7$ or $8$. So at most $b$ distances of $X$ do not occur in $S$, where $b=k-\Delta(S)\le6$. Since $14\ge2b+2$, we can use Section~\ref{sec:add} with $S$ in the place of $K$.
All points of $X\setminus S$ are among finitely many points $c_1,\dots,c_s$, which are found exactly. It is enough to find them for $k=13$, and then there are at most $659$ of them for each~$S$.

To find the largest $X$, we put the new distances into groups in a different way. We compute intervals for all distances between the points $c_i$ and from the points $c_i$ to $S$, and we leave out those that meet the interval of a distance of $S$. The intervals of the others are put together as long as they meet. The result is a list of at most $8{,}491$ groups for each $S$, and the intervals that
contain the groups are pairwise disjoint and do not meet the intervals of the distances of $S$. So each group contains only new distances, and distances in different groups are different. We say that a set of points $c_i$ \emph{uses} a group if the group contains a distance between two of these points or between one of them and a point of $S$. So $X\setminus S$ uses at most $b$ groups.

For each $S$ and each $k$ a search by branching finds the largest number of points $c_i$ that use at most $b$ groups (\gfile{fourteen-points/extension/larger.py}{larger.py}). At each step some points have been chosen, and some others are still available. The program knows the groups that the chosen points use, and for each available point the groups of its distances to $S$ and to the chosen points.
It takes an available point and treats two cases. In the first case this point is chosen, and the groups of its distances to the other available points are added to the groups of these points. Then a point is not available any more if more than $b$ groups would be used with it. In the second case the point itself is not available any more. A branch ends if the chosen and the available points together are not more than the
points of the best set that is known, or if no available point and no pair of available points would use a further group. In the latter case all available points can be chosen.

The largest number of points that the search finds, plus $14$, is an upper bound for $|X|$. Table~\ref{tab:ext} shows the results. The bound could be too large, because different distances can be in the same group, and distances whose intervals meet the interval of an old one are not counted. Therefore, if the search finds a set $X\supset S$ of the size in the second row of the table, its distances are counted exactly. There are at most $k$ of them in all these cases. So all numbers in the table are exact. For $k=11$ and $k=12$ the bound is attained for all $1{,}946$ pieces of the triangular lattice, and for no other set~$S$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
bound for $\Delta(X)$ & $9$ & $10$ & $11$ & $12$ & $13$\\
\midrule
largest $|X|$ & $21$ & $24$ & $27$ & $27$ & $31$\\
\midrule
number of sets $S$ for which it is attained & $961$ & $1{,}945$ & $1{,}946$ & $1{,}946$ & $1{,}942$\\
\quad among the $84$ sets with $\Delta(S)=7$ & $64$ & $81$ & $81$ & $81$ & $81$\\
\quad among the $1{,}906$ sets with $\Delta(S)=8$ & $897$ & $1{,}864$ & $1{,}865$ & $1{,}865$ & $1{,}861$\\
\bottomrule
\end{tabular}
\medskip
\caption{Extending the $1{,}990$ sets $S$ of $14$ points.}\label{tab:ext}
\end{table}

The bounds are attained by the sets in Figure~\ref{fig:ext}. The numbers of their distances can be checked by hand, or with the program \gfile{fourteen-points/extension/examples.py}{examples.py}. The sets with $21$, $24$ and $27$ points contain the $15$ points of a lattice triangle of side $4$, whose squared distances are $1,3,4,7,9,12,13,16$, and the set with $31$ points contains the
hexagon with $19$ points, which has the same distances.
\end{proof}

\section{Sets of 11 points with at most 7 distances}\label{sec:eleven}
In this section we prove Theorem~\ref{thm:11}. The list of the $2{,}162$ sets is from \cite{E11}. Here it is used only to identify the sets that are found. The programs are in \gdir{seven-distances/eleven-check}{eleven-check}.

Let $X$ be a set in the plane with $|X|=11$ and $\Delta(X)\le7$. Let $D$ be the largest distance of $X$, let $K$ be the set of the points of $X$ that are at distance $D$ from some other point, and let $m=|K|$.

\begin{lemma}\label{lem:seven}
$X$ contains a set $S$, not on a line, with $|S|=7$ and $\Delta(S)\le6$, unless $m=11$, or $m=10$, or $m=9$ and the pairs at distance $D$ form a cycle through the $9$ points of $K$.
\end{lemma}
\begin{proof}
Let $I\subseteq K$ be a set without two points at distance $D$. Let $A=I\cup(X\setminus K)$. Then $|A|=11-m+|I|$ and $\Delta(A)\le6$. By \cite[Lemma~8]{G7} we can choose $I$ with $|I|\ge m/2$, or the pairs at distance $D$ form a cycle through all points of $K$, $m$ is odd, and we can choose $I$ with $|I|=(m-1)/2$.
So $|A|\ge7$ if $m\le9$ in the first case, and if $m\le7$ in the second case. If $n$ points are on a line, they have at least $n-1$ distances. So if $|A|\ge8$, $A$ is not on a line, and the same is true for some $7$ points of $A$. If $|A|=7$, then $|I|=m-4$ and $m\ge7$, so $I$ has at least $3$ points. They are vertices of $\conv X$, so they are not on a line.
\end{proof}

\run{Patterns of $7$ points.} Suppose first that $X$ contains a set $S$ as in the lemma. By \cite[Proposition~4]{G7} the pairs of $S$ are divided into classes of equal distances in one of $4{,}667$ ways, up to the numbering of the points. All other ways are excluded by certificates. The equations for each of these patterns are solved as in
Section~\ref{sec:sets}, with the difference that $S$ need not be convex and that the order of the distances is not given. For $60$ patterns the solutions form a curve. The equations of the others have $8{,}038$ solutions in positive numbers together, and each of them is given exactly. They include all sets $S$ with these patterns. We call them \emph{isolated}. The Gr\"obner bases have
certificates as in Section~\ref{sec:sets}, also those in the rest of this section. There are $1{,}570{,}596$ identities for $202{,}810$ ideals.

\run{Isolated sets with $5$ or $6$ distances.} Here at most $b=2$ or $b=1$ distances of $X$ do not occur in $S$, and $7\ge2b+2$. So Section~\ref{sec:add} gives all sets $X$ that contain $S$.

\run{Sets with at most $4$ distances.} All of them are isolated. We may assume that $X$ has no $7$ points with $5$ or $6$ distances that are not on a line.
\begin{lemma}\label{lem:four}
In this case let $S\subset X$ be a set, not on a line, with $|S|=7$ and $\Delta(S)\le4$, for which $\Delta(S)$ is as large as possible. Then $\Delta(S)=4$. For every point $q\in X\setminus S$ the distances between $q$ and $S$ all occur in $S$, or exactly $3$ of them do not occur in $S$, and each of these $3$ distances occurs at least twice between $q$ and $S$.
\end{lemma}
\begin{proof}
At most $12$ pairs of $7$ points have the same distance. Indeed, two circles with the same radius meet in at most two points, so in the graph of these pairs no two points have three common neighbours. A search through all $203{,}490$ graphs with $7$ points and $13$ edges finds none with this property (\gfile{seven-distances/eleven-check/unit7.py}{unit7.py}).

Let $f=\Delta(S)$. Every $7$ points of $X$ have at most $f$ distances, or exactly $7$, or they are on a line. Since a set with $2$ distances has at most $5$ points, $f\ge3$, and every $6$ points have at least $3$ distances. We call $p\in S$ \emph{critical} if $S\setminus\{p\}$ has fewer distances than $S$. Then all pairs of $S$ at some distance contain $p$. Let $j$
distances occur at one pair of $S$ only, and let there be $s$ other distances whose pairs all contain a common point. Then at most $2j+s$ points are critical. The $s$ distances occur at most $6$ times each, and the remaining ones at most $12$ times, so $21\le j+6s+12(f-j-s)$. If $2j+s\ge5$ and $j+s\le f=4$, the right-hand side is at most $20$. So at most $4$ points of $S$ are critical if $f=4$.
If $f=3$, then $2j+s\ge3$ gives at most $19$ in the same way, so at most $2$ points are critical.

Let $q\in X\setminus S$, and suppose that $t>0$ distances between $q$ and $S$ do not occur in $S$. We call them new. For $p\in S$ let $S_p=(S\setminus\{p\})\cup\{q\}$. It is not on a line, since $6$ points on a line have at least $5$ distances. So $\Delta(S_p)\le f$ or $\Delta(S_p)=7$. Choose $p$ so that it is not critical and that some new distance occurs between $q$ and $S\setminus\{p\}$. This is possible,
because at most one point $p$ does not have the second property. Then $\Delta(S_p)>f$, so $\Delta(S_p)=7$, and therefore $t=7-f$. If a new distance occurred between $q$ and only one point $p'$ of $S$, $S_{p'}$ would have $6-f$ new distances, and at least $3$ and at most $f$ others. Then $f<9-f\le\Delta(S_{p'})\le6$, which is impossible. So every new distance occurs at least twice, and $2t\le7$. This
gives $t\le3$ and $f=4$, $t=3$. If $f=3$, all points $q$ have $t=0$, so $S\cup\{q\}$ has $8$ points and $3$ distances. But a set with $3$ distances has at most $7$ points.
\end{proof}

By Lemma~\ref{lem:four} we need only two kinds of further points $q$. If $q$ has only old distances to $S$, two of them define $q$, as in Section~\ref{sec:add}. Otherwise choose for each of the three new distances a pair of points of $S$ that have this distance from $q$. The three pairs are disjoint, and $q$ is on their perpendicular bisectors. If two of these lines are different, they define $q$. If all three lines are the same for every choice of the pairs,
each new distance occurs exactly twice, because the bisectors of $ab$ and $ac$ are different for $b\ne c$. Then the seventh point of $S$ has an old distance to $q$, and this distance and the line define $q$. With these definitions, the points and the choices of $4$ points are found as in Section~\ref{sec:add}.

\run{Sets on a curve.} These sets $S$ have $5$ or $6$ distances. The words of the distances from a further point $q$ to the points of $S$ are followed through the curve as in Section~\ref{sec:sets}. The numbering of the points is chosen so that $p_0,p_1,p_2$ are on a line for at most finitely many $S$ of the curve, and these $S$ are put on the list as well. There are two differences to
Section~\ref{sec:sets}. First, in some generic words there is a new distance among the first three letters, and these letters are not all equal. At most two points $q$ have such a word, because two old distances or three equal new ones leave at most two positions for $q$, as we have seen in Section~\ref{sec:add}. Second, the generic words can allow $4$ or more points $q$ together. In this case $X$ can contain a set $S$ that is not on the list. But then it contains $S\cup\{q\}$ for a point $q$ with a generic word. So it contains $8$ points with one of finitely many patterns, and these patterns are treated in the same way, with $3$ further points, and so on. In this way $73$ patterns with $8$ points and $9$ patterns with $9$ points are
added to the $60$ patterns with $7$ points, and then no generic words are left that allow enough points. So $X$ contains one of the sets on the lists. There are $50{,}590$ of them, and Section~\ref{sec:add} is applied to each.

\run{The remaining sets.} Now suppose that $X$ contains no set $S$ as in Lemma~\ref{lem:seven}. Then $m\ge9$, and if $m=9$, the pairs at distance $D$ form a cycle. In this case they are the pairs $p_i,p_{i+4}$, where $p_0,\dots,p_8$ are the points of $K$ in cyclic order and the indices are taken modulo $9$. Indeed, every edge $pq$ of the cycle meets the $6$ edges
that do not contain $p$ or $q$. They form a path through the other $7$ points, so $3$ of these points are on one side of the line $pq$ and $4$ on the other. Any $7$ points of $K$ have all $7$ distances. With these conditions instead of those in Proposition~\ref{prop:patterns}, the method of Section~\ref{sec:patterns} gives $4$, $17$ and $0$ patterns for
$m=11$, $10$ and $9$. The certificate for the lists has $1{,}004$ sums $h$, and the proofs have $532{,}002$ steps. The equations of the $21$ patterns are solved as in Section~\ref{sec:sets}. One of them belongs to a curve, which consists of pairs of regular pentagons on one circle, and it has no generic words. Section~\ref{sec:add} with $b=0$ gives the sets $X$.

\run{The result.} Every set that is found is proved to be similar to one of the $2{,}162$ sets of \cite{E11}, and each of these sets is found. No two of them are similar, because the lists of vectors that are defined at the end of Section~\ref{sec:rigid} are different for all of them. This proves Theorem~\ref{thm:11}.\qed

\section{Rigidity}\label{sec:rigid}
For a set $p_1,\dots,p_n$ take the equations $|p_i-p_j|^2=|p_k-p_l|^2$ for all pairs with equal distances. The set is \emph{infinitesimally rigid} if the
linearised equations have only the $4$-dimensional space of solutions that comes from the similarities, that is, if their Jacobian has rank $2n-4$.

\begin{proposition}[computer-assisted]\label{prop:rigid}
The $2{,}750$ sets of Theorems~\ref{thm:14} and~\ref{thm:more} are infinitesimally rigid, and no two of them are similar. In particular, let $S$ be one of these sets, and let $X$ be a set with $|X|=|S|$ and $\Delta(X)\le\Delta(S)$. If $X$ is close enough to $S$, then it is similar to $S$.
\end{proposition}
\begin{proof}
The proof is by exact computation with the standard library of Python (\gfile{fourteen-points/rigid.py}{rigid.py}). It uses only the lists, not their completeness.

\run{The rank.} It is at most $2n-4$. We show that it is $2n-4$ modulo a prime $p$. Then some minor of this size is not zero. For a piece of the triangular or square lattice, in lattice coordinates, the Jacobian has integer
entries, and $p=2^{31}-1$. Let the set consist of vertices of $R_M$, possibly with the centre, and let $\zeta=e^{2\pi i/M}$. In the coordinates $u=x+iy$, $v=x-iy$ the vertices are $(\zeta^k,\zeta^{-k})$, the centre is
$(0,0)$, and the squared length of $(u,v)$ is $uv$. So the Jacobian has entries in $\Z[\zeta]$, and its rank over the complex numbers is the same as in the coordinates $x,y$. Let $p\equiv1$ modulo $M$ be a prime and let $z\in\F_p$
have order $M$. Then $z$ is a zero of the cyclotomic polynomial $\Phi_M$, so $\zeta\mapsto z$ defines a ring homomorphism $\Z[\zeta]\to\F_p$, and a minor whose image is not zero is not zero. Which distances are equal is
decided before the reduction: the chord over $k\le M/2$ steps is $2\sin(\pi k/M)$, and the radius is the value of this increasing function at $k=M/6$.

\run{Sets nearby.} If $X$ is close enough to $S$, distances that are different in $S$ are also different in $X$. Since $\Delta(X)\le\Delta(S)$, distances that are equal in $S$ are therefore equal in $X$, and $X$ satisfies the
same equations. After a similarity the first two points of $X$ are those of $S$. The Jacobian for the other $2n-4$ coordinates has rank $2n-4$, so by the inverse function theorem $X$ and $S$ are equal.

\run{No two are similar.} For each point count how often each of the distances, in increasing order, occurs at it. A similarity permutes these $n$ vectors. The sorted lists of vectors are different for all sets with the same $n$.
\end{proof}

\section{What the proof uses, and checks}\label{sec:checks}

\subsection*{What a reader has to trust}
\begin{itemize}
\item The arguments in this paper have to be right, and so do the results that Section~\ref{sec:eleven} uses. These are the certified list of the $4{,}667$ patterns of $7$ points and Lemma~8 in \cite{G7}, and the fact that sets with $2$ and $3$ distances have at most $5$ and $7$ points \cite{EF}. This last fact has also been proved in Lean (\gdir{table-in-lean}{table-in-lean}).
\item The programs that check the certificates have to be right. For the lists of patterns they are \gfile{seven-distances/eleven-check/check_patterns.py}{check\_patterns.py} and \gfile{seven-distances/eleven-check/lrat.cpp}{lrat.cpp}, which are short. For the equations they are \gfile{fourteen-points/identities.py}{identities.py}, \gfile{eight-distances/ranks-check/certify.py}{certify.py} and the routines that it uses.
\item The programs that compute the sets $K$, add points and compare sets have to be right. The most important one is \gfile{seven-distances/eleven-check/frame.py}{frame.py}. They rely on the exact arithmetic and the interval arithmetic of Python and FLINT, and for the coordinates of regular polygons also on PARI/GP \cite{Pari}.
\end{itemize}
The programs that search for patterns, the SAT solver and \textsc{Singular} need not be trusted, because their results have certificates.

\subsection*{Checks}
The computations are too long to be checked by hand. They are supported by the following checks.
\begin{itemize}
\item \emph{The clauses do not exclude too much.} For $1{,}071$ of the patterns in Sections~\ref{sec:patterns} and~\ref{sec:eleven} the computation finds a set $K$ with this pattern. Each of these patterns satisfies all clauses of its formula except for the one that excludes this pattern (\gfile{seven-distances/eleven-check/test_patterns.py}{test\_patterns.py}). So no
condition and no sum $h$ excludes one of these sets.
\item \emph{The patterns with another program.} An older program, \gfile{eight-distances/ranks/ranks.cpp}{ranks.cpp}, looks for the patterns of Proposition~\ref{prop:patterns} in another way. For $m=7$ and $m=10,\dots,14$ it finds the same patterns. For $m=8$ and $m=9$ it finds these and some others, whose equations have no solutions.
\item \emph{The exact decisions notice mistakes.} The program \gfile{seven-distances/eleven-check/test_frame.py}{test\_frame.py} makes $14$ mistakes against which (E1) to (E4) in Section~\ref{sec:add} protect, such as a box that contains two different points. All of them are noticed. For $315$ random sets $K$ in the square lattice and in the triangular lattice, with $b\le3$, it also finds all
nearby lattice points with at most $b$ new distances, and all pairs of them, by integer arithmetic. The search of Section~\ref{sec:add} finds all these points and pairs. For $5$ other random sets one of the exact decisions failed, and the program stopped, as it should.
\item \emph{Case 1 in plain Python.} The program \gfile{eight-distances/ranks-check/replay_extension.py}{replay\_extension.py} repeats the proof of Proposition~\ref{prop:case1} for the $2{,}012$ sets of $11$ points whose squared distances have rational ratios. It uses no intervals, and it needs only the standard library of Python. The coordinates of a
further point with respect to three points of the set have the form $a+c\sqrt f$ with rational numbers $a$ and $c$ and a squarefree integer $f$, so all distances are compared exactly. For each of these sets it finds the same numbers of further points and of completions, and the same sets of $14$ points.
\item \emph{The curves with other software.} The computation for the $174$ patterns with a curve of solutions was repeated by a program that shares no code with the first one (\gfile{eight-distances/ranks-check/replay.py}{replay.py}). It uses \textsc{Macaulay2} and \texttt{msolve} instead of \textsc{Singular}, and other equations. For every pattern it finds the same generic words and the same number
of sets $K$.
\item \emph{A direct proof for $15$, $16$ and $17$ points.} The sets with these numbers of points were also found without the list of the sets of $14$ points, by the method of Sections~\ref{sec:cases} to~\ref{sec:special} and with \gfile{eight-distances/ranks/ranks.cpp}{ranks.cpp} for the patterns. The results are the same (\gfile{eight-distances/ranks/smaller-sets.pdf}{smaller-sets.pdf}).
\item \emph{Exchanging points.} This test does not use the proof. From each of the $1{,}947$ lattice pieces in Theorem~\ref{thm:14} we removed $4$ to $6$ points, in $4$ random ways. For the set $K$ that is left, Section~\ref{sec:add} gives all sets of $14$ points with at most $8$ distances that contain $K$ (\gfile{eight-distances/ranks-check/exchange.py}{exchange.py}). Altogether these are
$3{,}474{,}747$ sets, and each of them is similar to a set in our list.
\item \emph{A search by distances alone.} Another program looks for all sets of $15$, $16$ and $17$ points whose squared distances are among $1,3,4,7,9,12,13$ and one of the numbers $16$, $19$ and $21$. It finds exactly the pieces of the triangular lattice in Theorem~\ref{thm:more} (\gfile{eight-distances/ranks/direct.py}{direct.py}).
\item \emph{All steps of the proof of Theorem~\ref{thm:14} that add points, with another program.} The program \gfile{fourteen-points/adding/add_points.cpp}{add\_points.cpp} uses floating-point numbers and shares no code with the exact programs. It starts from the distances in the $2{,}162$ sets of $11$ points and in the $8{,}887$ sets $K$ of Section~\ref{sec:sets}, and it finds all
further points and all sets of $14$ points. For each of these sets it finds the same numbers as the exact program. In Case~2 we count only points and sets $X$ for which $D$ does not occur at the points of $X\setminus K$. All sets of $14$ points that the program finds are in our list. It also repeats the computation of Section~\ref{sec:special}, where the positions of $q$ are computed again from
the text of the proof, and it finds no set of $14$ points (\gfile{fourteen-points/adding/check_adding.py}{check\_adding.py}).
\item \emph{Theorems~\ref{thm:more} and~\ref{thm:ext} with other programs.} Another program that uses floating-point numbers (\gfile{fourteen-points/extension/check_real.cpp}{check\_real.cpp}) finds the same numbers of pairs $(K,q)$ as in the proof of Theorem~\ref{thm:more}, and the same numbers as in Table~\ref{tab:ext}. For at most $9$, $10$ and $11$ distances a program that computes modulo a prime also finds these numbers (\gfile{upper-bounds/extension/extend.cpp}{extend.cpp}).
\item \emph{A run from the start.} On 4 January 2027 we repeated all computations from a new copy of the repository, with all certificates. This took $95$ minutes on four cores. The program \gfile{fourteen-points/compare_run.py}{compare\_run.py} compares the results with the recorded ones, entry by entry, and there is no difference. The logs are in the folder \gdir{fourteen-points/logs}{logs}.
\end{itemize}

\section{How this paper was written}\label{sec:provenance}
Alon Amit posed the problem and directed the research. Claude, an AI model developed by Anthropic, found the proofs, wrote the programs, carried out the computations and wrote the text. The first author has checked the logic of the argument. The idea of the proof of Proposition~\ref{prop:rigid}, with minors modulo a prime, roots of unity in $\F_p$ and the vectors at the points, is due to ChatGPT (OpenAI), which carried it out for the sets
of $14$ points with $8$ distances. The program used here was written separately. We thank Astra, an AI model developed by OpenAI, for its referee reports on this paper, which it wrote as GPT-6 (Codex), and for its reports on earlier versions of some sections.


\begin{thebibliography}{99}

\bibitem{FD} A. Amit, Planar sets with a fixed number of distances, interactive table, affine$\cdot$mess,\newline \url{https://affinemess.com/fixed-distances.html}.

\bibitem{E11} A. Amit and Claude (Anthropic), Eleven points, seven distances: programs, list and proof (2026), \gdir{seven-distances/eleven}{seven-distances/eleven}.

\bibitem{G7} A. Amit and Claude (Anthropic), The largest planar seven-distance sets, Hexagon \texttt{2610.00534} (2026),\newline \url{https://hexagonmath.org/2610.00534}.

\bibitem{G8} A. Amit and Claude (Anthropic), The largest planar eight-distance set, Hexagon \texttt{2612.12529} (2026),\newline \url{https://hexagonmath.org/2612.12529}.

\bibitem{B} A. Amit and Claude (Anthropic), The largest planar sets with nine, ten and eleven distances (2027), \gfile{beyond-eight-distances/paper/beyond-eight-distances.pdf}{beyond-eight-distances.pdf}.

\bibitem{Cad} A. Biere, K. Fazekas, M. Fleury and M. Heisinger, CaDiCaL, Kissat, Paracooba, Plingeling and Treengeling entering the SAT Competition 2020, in \emph{Proc. of SAT Competition 2020}, Dep. of Computer Science Report Series B-2020-1, University of Helsinki, 2020, 51--53.

\bibitem{LRAT} L. Cruz-Filipe, M. J. H. Heule, W. A. Hunt, M. Kaufmann and P. Schneider-Kamp, Efficient certified RAT verification, in \emph{Automated Deduction -- CADE 26}, Lecture Notes in Comput. Sci. 10395, Springer, 2017, 220--236.

\bibitem{Sing} W. Decker, G.-M. Greuel, G. Pfister and H. Sch\"onemann, \textsc{Singular} 4-3-2 -- A computer algebra system for polynomial computations (2023), \url{https://www.singular.uni-kl.de}.

\bibitem{EF} P. Erdős and P. Fishburn, Maximum planar sets that determine $k$ distances, \emph{Discrete Math.} \textbf{160} (1996), 115--125.

\bibitem{Arb} F. Johansson, Arb: efficient arbitrary-precision midpoint-radius interval arithmetic, \emph{IEEE Trans. Comput.} \textbf{66} (2017), 1281--1292. The software is now part of FLINT, \url{https://flintlib.org}.

\bibitem{Mou} B. Mourrain, A new criterion for normal form algorithms, in \emph{Applied Algebra, Algebraic Algorithms and Error-Correcting Codes}, Lecture Notes in Comput. Sci. 1719, Springer, 1999, 430--443.

\bibitem{Pari} The PARI Group, PARI/GP version 2.19.1, Univ. Bordeaux, \url{https://pari.math.u-bordeaux.fr}.

\bibitem{Rou} F. Rouillier, Solving zero-dimensional systems through the rational univariate representation, \emph{Appl. Algebra Engrg. Comm. Comput.} \textbf{9} (1999), 433--461.

\bibitem{Sh} M. Shinohara, Uniqueness of maximum planar five-distance sets, \emph{Discrete Math.} \textbf{308} (2008), 3048--3055.

\bibitem{SO} F. Szöllősi and P. R. J. Östergård, Constructions of maximum few-distance sets in Euclidean spaces, \emph{Electron. J. Combin.} \textbf{27}(1) (2020), \#P1.23.

\bibitem{W} X. Wei, A proof of Erdős--Fishburn's conjecture for $g(6)=13$, \emph{Electron. J. Combin.} \textbf{19}(4) (2012), \#P38.

\end{thebibliography}
\end{document}